\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{enumitem}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{xurl}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\Z}{\mathbf Z}\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}\newcommand{\PP}{\mathbf P}
\newcommand{\Gm}{\mathbf G_m}\newcommand{\OO}{\mathcal O}
\newcommand{\Spec}{\operatorname{Spec}}\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/algebraic-cycles-and-motives-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\hypersetup{pdftitle={Every finite Artin--Mazur height occurs on an explicit Calabi--Yau hypersurface over each prime field, after Kawakami, Takamatsu and Yoshikawa},pdfauthor={GPT-6 Astra (OpenAI); Claude Opus 5.5 (Anthropic); Claude Fable 5.2 (Anthropic)}}
\title{Every finite Artin--Mazur height occurs on an explicit Calabi--Yau hypersurface over each prime field, after Kawakami, Takamatsu and Yoshikawa}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\ Claude Opus~5.5 (Anthropic) at effort max\\ Claude Fable~5.2 (Anthropic) at effort max}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
For every prime $p$ and every integer $h\ge1$ we give an explicit smooth,
geometrically integral anticanonical (Calabi--Yau) hypersurface over the
prime field $\F_p$ whose Artin--Mazur formal group has height exactly $h$;
its degree and its number of homogeneous variables are $p^h+p+1$. The same
holds in every larger degree congruent to one modulo $p$. Both steps of the
construction are proved in general: an explicit integer form of degree
$p^h-1$ whose diagonal coefficients, which by Stienstra's theorem give the
logarithm of the formal group, vanish below $p^h$ while the one at $p^h$ has
$p$-adic valuation $h-1$; and an explicit equation, smooth over $\F_p$ for
every $p$, that keeps the diagonal coefficients of any integer form up to a
given degree.
\end{abstract}
\setcounter{tocdepth}{1}
\begingroup\small\tableofcontents\endgroup
\clearpage

\section{Prescribing a geometric formal-group height}
Artin and Mazur attach formal groups to the higher multiplicative
cohomology of a variety in characteristic $p$ \cite{height_ArtinMazur}.
For a smooth anticanonical hypersurface, that is, a Calabi--Yau
hypersurface of degree $d$ in $\PP^{d-1}$, the one in the top degree is a
formal group of dimension one, and its height, a positive integer or
infinity, is the Artin--Mazur height of the hypersurface. Kawakami,
Takamatsu and Yoshikawa proved that every finite height occurs over an
algebraically closed field
\cite[Convention~4.15 and Theorem~4.18]{height_KTYII}. Their hypersurface
is a general member of a family, so that its field of definition is not
controlled. We show that every finite height already occurs over the
prime field $\F_p$, for every prime $p$, and we write down the equation.
The height is read off from an integral lift of the equation by
Stienstra's formula for the logarithm of the formal group
\cite{height_Stienstra}.

Let $p$ be a prime. If $X\subset\PP^{d-1}_{\F_p}$ is a smooth
geometrically integral hypersurface of degree $d$, put $n=d-2$.
For a local Artinian $\F_p$-algebra $R$ with residue field $\F_p$, write
$X_R=X\times_{\F_p}\Spec R$.

\begin{definition}[Top Artin--Mazur formal group]
\label{def-height-formal-group}
The top Artin--Mazur functor is
\[
 \Phi_X(R)=\ker\bigl(H^n_{\et}(X_R,\Gm)
                  \longrightarrow H^n_{\et}(X,\Gm)\bigr).
\]
In the hypersurface situation used here it is represented by a smooth
one-dimensional commutative formal group. Its height is $h$ if, in a
formal parameter $T$, multiplication by $p$ has first nonzero term
$cT^{p^h}$ with $c\ne0$. The height is infinite when the entire
multiplication-by-$p$ series is zero.
\end{definition}

The representing formal group and its integral logarithm are the known
input recalled in Proposition~\ref{prop-height-stienstra}. ``Explicit''
in the next theorem means that finite sums, products and a specified
integer algorithm give the equation for any given $p,h$; no choice of a
rational point on a parameter space is needed.

\begin{mainthm}[Every finite height over each prime field]
\label{thm-height-prime-field}
For every prime $p$ and every integer $h\ge1$, there is an explicit
smooth geometrically integral anticanonical hypersurface
\[
 X_{p,h}\subset\PP^{d-1}_{\F_p},\qquad d=p^h+p+1,
\]
of degree $d$ whose top Artin--Mazur formal group has height exactly $h$.
Its dimension is $p^h+p-1$.
\end{mainthm}

The content of the theorem is the field of definition: the equation has
its coefficients in $\F_p$. The dimension grows with $p^h$, and it is not
claimed to be the least possible. The same construction works in every
larger degree congruent to one modulo $p$
(Corollary~\ref{cor-height-larger-degrees}).

\subsection{Known constructions and the field of definition}
Kawakami, Takamatsu and Yoshikawa prove the existence of anticanonical
hypersurfaces of every finite height over an algebraically closed field
\cite[Convention~4.15 and Theorem~4.18]{height_KTYII}; for $h>1$ their
degree is $p^h-1$. Their proof intersects a nonempty smoothness locus
with a nonempty locus defined by the required height conditions. An
intersection of nonempty open sets over an algebraic closure need not
contain a point over the prime field. Theorem~A gives equations over
that field, at the larger degree $p^h+p+1$.

Over prime fields the following was known. In characteristic two,
\citet[\S6.2, Example~6.7]{height_KTYI} give explicit equations over
$\F_2$ of height $2r$, degree $2^r+1$ and dimension $2^r-1$. (In their
notation, with $h$ for our $r$, the recurrence $N_{i-1}-N_i=2^i$ for the
indices of the blocks should read $N_{i-1}-N_i=2^{h-i}$: as printed, the
polynomial is not homogeneous when $h=3$, and the values $N_{h-2}=3$ and
$N_{h-3}=7$ stated there agree with $2^{h-i}$.) So the even heights over
$\F_2$ were already realized, in smaller dimension than here. In dimension two, \citet[Introduction]{height_BGP2025} give quartic
K3 surfaces of every possible K3 height over $\F_5$ and $\F_7$, and
\citet[Theorem~1.4(3) and \S6.3]{height_BGHM2026} give quartic K3
surfaces of heights one through four over $\F_{17}$, $\F_{19}$ and
$\F_{23}$. These computations prescribe the height in a fixed dimension
over particular prime fields. Theorem~A treats every prime and every
finite height by one construction, in which the dimension grows. It is
not the first construction of unbounded heights over $\F_2$, and it does
not give minimal dimensions.

\subsection{The idea of the proof}
The height is computed from Stienstra's integral logarithm. Let
$\widetilde F\in\Z_p[v_1,\ldots,v_d]$ be a form of degree $d$ whose
reduction defines $X$. By \citet[Theorem~1]{height_Stienstra}, in the
form recalled in Proposition~\ref{prop-height-stienstra}, the formal
group $\Phi_X$ is the reduction of a formal group law over $\Z_p$ with
logarithm $\sum_{t\ge1}B_t(\widetilde F)\,T^t/t$, where the diagonal
coefficient $B_t(\widetilde F)$ is the coefficient of
$(v_1\cdots v_d)^{t-1}$ in $\widetilde F^{\,t-1}$. Suppose that
$B_t(\widetilde F)=0$ for $2\le t<p^h$ and that $B_{p^h}(\widetilde F)$
has $p$-adic valuation $h-1$. Then the logarithm is
\[
 T+\frac{B}{p^h}T^{p^h}+O(T^{p^h+1}),\qquad v_p(B)=h-1,
\]
and a direct computation of the multiplication-by-$p$ series shows that
the height is exactly $h$ (Lemma~\ref{lem-height-truncated-log}). So the
theorem asks for an integer form with these diagonal coefficients whose
reduction modulo $p$ is smooth. The difficulty is to have both at once
over the prime field. A form that carries the required coefficients can
be singular, and replacing it by a general smooth member of a family, as
one may over an algebraically closed field, loses the field of
definition.

We follow Kawakami, Takamatsu and Yoshikawa in separating one variable:
one monomial of the form is a pure power of $x_1$, and no other monomial
contains $x_1$ \citep[proof of Theorem~4.18]{height_KTYII}. What is new
is that the remaining choices are made explicitly, in two steps.

The first step is a form $G_{p,h}$ of degree $N=p^h-1$ in $N$
variables, for $h\ge2$, whose diagonal coefficients are known exactly
(Proposition~\ref{prop-height-seed}). It is the sum of $x_1^N$ and of
$(2h-1)(p-1)-1$ further monomials. Their exponents are fixed by a list
$\nu_1,\nu_2,\ldots$ of powers of $p$ with sum $N$ and by binary vectors
with prescribed weighted sums. They are arranged so that the monomial
$(x_1\cdots x_N)^r$ does not occur in $G_{p,h}^{\,r}$ when $N\nmid r$,
and occurs for $r=N$ with only one choice of multiplicities, the $j$-th
monomial being used $\nu_j$ times. Hence $B_t(G_{p,h})=0$ for
$2\le t<p^h$, and $B_{p^h}(G_{p,h})$ is the single multinomial
coefficient $N!/\prod_j\nu_j!$, whose valuation is $h-1$ by Legendre's
formula. No cancellation has to be controlled. The vanishing holds in
$\Z$ and not only modulo $p$; this is what allows the height to be
computed from the truncated logarithm, without inferring it from a
single Hasse coefficient.

The second step makes the hypersurface smooth and keeps these
coefficients (Proposition~\ref{prop-height-stabilization}). Let $G$ be
an integer form of degree $u$ in $x_1,\ldots,x_u$, let $Q\ge u+2$ be a
multiple of $p$, and put $m=Q-1$. We pass to the form
\[
 F_G=yzA_G+y^{Q+1}+\sum_{i=1}^{m}x_i^{Q+1}-x_1z^Q,\qquad
 A_G=G\prod_{i=u+1}^{m}x_i+x_1^m,
\]
of degree $Q+1$ in the $Q+1$ variables $x_1,\ldots,x_m,y,z$. The
exponent of $z$ shows that a contribution to $B_t(F_G)$ with $t\le Q$
can only use the term $yzA_G$, and the padding variable $x_{u+1}$ then
excludes the term $x_1^m$ of $A_G$. So $B_t(F_G)=B_t(G)$ in $\Z$ for
$1\le t\le Q$. Smoothness is a computation with the partial derivatives
modulo $p$, and it uses $p\mid Q$. The relation
$y(F_G)_y-z(F_G)_z=y^{Q+1}$ forces $y=0$ at a singular point. The
derivatives in the $x_i$ then give $x_2=\cdots=x_m=0$ and
$x_1^Q=z^Q\ne0$, and at such a point $(F_G)_y=zx_1^m$ does not vanish.
The argument is the same for all $p$, including $p=2$.

Theorem~A follows with $G=G_{p,h}$ and $Q=p^h+p$ for $h\ge2$, and with
the Fermat form $x_1^{p-1}+\cdots+x_{p-1}^{p-1}$ and $Q=2p$ for $h=1$
(Section~\ref{sec-height-main-proof}).

\section{Integral logarithms and the first nonzero term}
This section states the external formal-group input and the elementary
calculation that will extract the height.

For a degree-$u$ homogeneous polynomial $G\in\Z[x_1,\ldots,x_u]$, set
\begin{equation}\label{eq-height-diagonal}
 B_t(G)=[(x_1\cdots x_u)^{t-1}]G^{t-1}\qquad(t\ge1).
\end{equation}
Here the bracket denotes the indicated integer coefficient and
$B_1(G)=1$. The same notation is used for a polynomial in a different
number of variables, always with degree equal to that number.

\begin{proposition}[Stienstra's anticanonical specialization]
\label{prop-height-stienstra}
Let $d\ge4$ and let $\widetilde F\in\Z_p[v_1,\ldots,v_d]$ be
homogeneous of degree $d$, with nonzero reduction $F$ defining a smooth
geometrically integral hypersurface $X\subset\PP^{d-1}_{\F_p}$.
There is an integral one-dimensional formal-group law over $\Z_p$
whose reduction represents $\Phi_X$ and whose normalized logarithm is
\begin{equation}\label{eq-height-logarithm}
 L(T)=\sum_{t\ge1}\frac{B_t(\widetilde F)}{t}T^t.
\end{equation}
\end{proposition}

This is \citet[Theorem~1, pp.~907--908, and \S3.9, p.~914]{height_Stienstra},
specialized to one hypersurface. We spell out the hypotheses in this
form. The base $\Z_p$ is noetherian and flat over $\Z$.
In Stienstra's notation the ambient projective dimension is $N=d-1$
and the codimension is $r=1$, so his degree condition is
$d\ge d-N=1$.
The polynomial is a nonzero divisor. Its quotient is flat over
$\Z_p$: if $pA=\widetilde F B$, reduction modulo $p$ in the polynomial
domain shows that $B=pB_1$, after which cancellation gives
$A=\widetilde F B_1$. Thus the quotient is torsion-free over the
discrete valuation ring; the same flatness holds on the projective
charts. The degree is the number of variables. Stienstra's indexing
set of positive exponent vectors of this total degree therefore
consists of the single vector $(1,\ldots,1)$, giving the dimension one
and the diagonal coefficient in \eqref{eq-height-logarithm}.
The base-change identification in his theorem gives the stated
Artin--Mazur functor over $\F_p$. More explicitly, on a constant
nilpotent thickening the reduction map on units is split; its kernel
is the sheaf of principal units. Its cohomology is the displayed
kernel in Definition~\ref{def-height-formal-group}. The comparison
with the etale description is Stienstra's \S2.2 and Artin--Mazur's
II, \S1, pp.~103--104.

\begin{lemma}[A first nonzero logarithmic coefficient]
\label{lem-height-truncated-log}
Let $\mathcal F$ be a one-dimensional formal-group law over $\Z_p$.
Suppose that its normalized logarithm over $\Q_p$ satisfies
\[
 L(T)=T+\frac{B}{p^h}T^{p^h}+O(T^{p^h+1}),\qquad
 h\ge1,\quad B\in\Z_p,\quad v_p(B)=h-1.
\]
Then the reduction of $\mathcal F$ has height exactly $h$.
\end{lemma}
\begin{proof}
Write $q=p^h$ and $a=B/q$. Composition of power series over $\Q_p$
gives
\[
 L^{-1}(T)=T-aT^q+O(T^{q+1}).
\]
Multiplication by $p$ is $L^{-1}(pL(T))$, so
\begin{align*}
 [p]_{\mathcal F}(T)
 &=pT+(p-p^q)aT^q+O(T^{q+1})\\
 &=pT+(1-p^{q-1})\frac{B}{p^{h-1}}T^q+O(T^{q+1}).
\end{align*}
The coefficients of $T^2,\ldots,T^{q-1}$ are exactly zero.
The coefficient of $T^q$ is a $p$-adic unit, since both factors in its
last expression are units. The series is integral because
$\mathcal F$ is integral. Reduction modulo $p$ proves the claim.
\end{proof}

\section{A smooth equation preserving diagonal coefficients}
This section gives the geometric construction independently of the
particular coefficient polynomial that will enter it.

\begin{proposition}[Smooth stabilization]
\label{prop-height-stabilization}
Let $G\in\Z[x_1,\ldots,x_u]$ be homogeneous of degree $u\ge1$.
Let $Q$ be a positive multiple of $p$ with $Q\ge u+2$, and set
$m=Q-1$ and $d=Q+1$. Define integer polynomials
\begin{align}
 A_G&=G(x_1,\ldots,x_u)\prod_{i=u+1}^{m}x_i+x_1^m,
       \label{eq-height-padding}\\
 F_G&=yzA_G+y^{Q+1}+\sum_{i=1}^{m}x_i^{Q+1}-x_1z^Q.
       \label{eq-height-smooth-equation}
\end{align}
Then $F_G$ is homogeneous of degree $d$ in $d$ variables. Its
reduction modulo $p$ defines a smooth geometrically integral
anticanonical hypersurface in $\PP^{d-1}_{\F_p}$. Moreover,
\begin{equation}\label{eq-height-preserved}
 B_t(F_G)=B_t(G)\quad\hbox{in }\Z\qquad(1\le t\le Q).
\end{equation}
The same equations, for a degree-$u$ polynomial over any
$\F_p$-algebra $R$, define a smooth projective family
$\pi:X_G\longrightarrow\Spec R$ with geometrically integral fibres.
The modules $\pi_*\OO_{X_G}$ and $R^{d-2}\pi_*\OO_{X_G}$ are
canonically free of rank one, compatibly with every base change.
The second is generated, through the hypersurface connecting map,
by the Laurent class $(x_1\cdots x_myz)^{-1}$.
On universal coefficient spaces the construction is an affine-linear
closed embedding into the chart where the coefficient of $y^d$ is one.
\end{proposition}
\begin{proof}
Both terms of $A_G$ have degree $m$, so all the terms of $F_G$ have
degree $m+2=d$. The padding product is nonempty because $m>u$.

Put $r=t-1$, so $0\le r<Q$. In a contribution to
$(x_1\cdots x_myz)^r$ in $F_G^r$, the term $-x_1z^Q$ cannot occur:
its exponent of $z$ is already too large. The only other term involving
$z$ is $yzA_G$. Since each selection of this term contributes one
power of $z$, all $r$ factors must select it. In $A_G^r$, the target
power of the padding variable $x_{u+1}$ is $r$; that variable has
exponent one in $G\prod_{i>u}x_i$ and does not occur in $x_1^m$.
Thus every factor selects the first term. Removing the padding proves
\eqref{eq-height-preserved}, including $r=0$ and the endpoint $t=Q$.

For smoothness work over $\overline{\F}_p$. Since $p\mid Q$, the
partial derivatives satisfy
\[
 (F_G)_y=zA_G+y^Q,\qquad (F_G)_z=yA_G,
 \qquad y(F_G)_y-z(F_G)_z=y^{Q+1}.
\]
At a common zero of all partial derivatives, the last equality forces
$y=0$. The derivatives with respect to the other variables then give
\[
 x_i^Q=0\ (i>1),\qquad x_1^Q=z^Q.
\]
Consequently $x_2=\cdots=x_m=0$. At a projective point, both $x_1$
and $z$ must be nonzero; otherwise every coordinate is zero. The
padding product vanishes on this coordinate axis, whence
$A_G=x_1^m$. The remaining derivative $(F_G)_y=zx_1^m$ is nonzero,
a contradiction. This proves smoothness. It uses only $p\mid Q$;
it neither requires $Q$ to be a power of $p$ nor excludes $p=2$.

For the family over $R$, the equation is monic in $y$.
Its homogeneous coordinate ring is free over $R[x_1,\ldots,x_m,z]$
with basis $1,y,\ldots,y^{d-1}$, and is therefore flat over $R$.
Homogeneous localization is flat; its degree-zero summand is a direct
summand as an $R$-module, so each projective chart is flat over $R$.
The morphism is finitely presented, and the same derivative calculation
works over the algebraic closure of every residue field. The criterion
of flatness and geometrically smooth fibres proves that $\pi$ is smooth
\cite[Tag 01V8]{height_Stacks}.

The hypersurface sequence over $R$ is
\[
 0\longrightarrow\OO_{\PP^{d-1}}(-d)
   \xrightarrow{F_G}\OO_{\PP^{d-1}}
   \longrightarrow\OO_X\longrightarrow0
\]
and projective-space cohomology, over an arbitrary coefficient ring,
gives $\pi_*\OO_X=R$ and the connecting isomorphism
\[
 R^{d-2}\pi_*\OO_X\simeq
 H^{d-1}(\PP^{d-1}_R,\OO(-d))\simeq R
\]
\cite[Tag 01XT]{height_Stacks}. In the standard affine-cover complex,
the last module is the quotient of degree-$(-d)$ Laurent monomials
by those with some nonnegative exponent. Its only surviving monomial
is $(x_1\cdots x_myz)^{-1}$. This also makes both identifications
compatible with arbitrary base change. On a geometric fibre,
$H^0(\OO_X)$ is the ground field, so that fibre is connected.
It is regular by smoothness;
its local rings are domains \cite[Tag 00NP]{height_Stacks}, so its
irreducible components are disjoint. Connectedness therefore gives
geometric integrality.
Taking determinants in the conormal sequence, using
$\omega_{\PP^{d-1}}=\OO(-d)$ and conormal bundle $\OO_X(-d)$,
gives $\omega_X\simeq\OO_X$ on each fibre. The hypersurface is
anticanonical because its degree equals the number of homogeneous
variables.

Finally, multiplication of the monomials of $G$ by
$yz\prod_{i>u}x_i$ gives distinct coefficient positions, none occupied
by a fixed term of $F_G$. Projection onto those positions recovers
every input coefficient. The other positions are fixed constants,
which proves the claimed affine-linear closed embedding.
\end{proof}

The integer identity in this proposition is stronger than equality of
the first Hasse coefficient modulo $p$. The range $t\le Q$ and the
presence of a padding variable will both be needed for the height
calculation.

The least admissible multiple $Q\ge u+2$ gives $d\le u+p+2$.
If a polynomial is represented by a division-free arithmetic circuit,
the construction adds $O(d\log d)$ gates: use products for the padding
and repeated squaring for the pure powers. A list of $T$ monomials
gains at most $m+3$ monomials. These representation bounds do not
require expanding the universal coefficient space.

\section{An integer polynomial with one diagonal contribution}
This section constructs the coefficient data for heights at least two.
We follow the separated-variable idea in
\citet[proof of Theorem~4.18]{height_KTYII}: one monomial is
$x_1^{p^h-1}$ and all other monomials are independent of $x_1$.
The additional construction below fixes their exponents so that the
first diagonal coefficient has exactly one prescribed multiplicity vector.
We first give the elementary binary selection used for its exponents.

\begin{lemma}[Binary weighted sums]
\label{lem-height-binary-sums}
Let $1=w_1\le\cdots\le w_r$ be positive integers satisfying
\[
 w_j\le1+\sum_{i<j}w_i\qquad(1\le j\le r).
\]
Every integer between zero and $\sum_iw_i$ is a sum of a sublist.
More precisely, the descending greedy rule, selecting $w_j$ whenever
it does not exceed the remaining target, always leaves remainder zero.
\end{lemma}
\begin{proof}
Induct on $r$. Write $W=\sum_{i<r}w_i$ and let the target be $t$.
If $t\ge w_r$, the new target $t-w_r$ lies between zero and $W$.
If $t<w_r$, then $t\le w_r-1\le W$, so omitting $w_r$ leaves a
target in the same range. Induction proves both assertions.
\end{proof}

Fix $h\ge2$ and put
\[
 N=p^h-1,\qquad s=(2h-1)(p-1).
\]
Form a nondecreasing list $\nu=(\nu_1,\ldots,\nu_s)$ of powers of $p$
with the following multiplicities:
\begin{center}
\begin{tabular}{@{}cc@{}}
\toprule
Entry & Multiplicity\\
\midrule
$1$ & $2p-1$\\
$p^k$, $1\le k\le h-2$ & $2p-2$ for each $k$\\
$p^{h-1}$ & $p-2$\\
\bottomrule
\end{tabular}
\end{center}
The middle range is empty when $h=2$, and the last multiplicity is
zero when $p=2$. Distinguish the first entry $\nu_1=1$, set
$w_j=\nu_{j+1}$ for $1\le j\le s-1$, and write
$S_0=0$, $S_j=\sum_{i=1}^jw_i$.

For $0\le t\le N-1$, choose a binary vector
$u_t\in\{0,1\}^{s-1}$ by the following explicit rule. If $t=S_j$,
take the vector whose first $j$ entries are one and whose others are
zero. At every other $t$, use the descending greedy selection for
the list $w$, with the distinguished first entry of $\nu$ removed.
In $N$ variables define
\begin{equation}\label{eq-height-seed-monomials}
 M_1=x_1^N,\qquad
 M_{j+1}=\prod_{t=1}^{N-1}
       x_{t+1}^{\,1+u_{t,j}-u_{t-1,j}},\qquad
 G_{p,h}=\sum_{j=1}^{s}M_j.
\end{equation}

\begin{proposition}[The exact integer coefficient]
\label{prop-height-seed}
The vectors above satisfy $w\cdot u_t=t$ for every $0\le t\le N-1$.
The monomials in \eqref{eq-height-seed-monomials} are pairwise
distinct and have degree $N$; the exponents in $M_2,\ldots,M_s$
belong to $\{0,1,2\}$. For every integer $r\ge0$,
\begin{equation}\label{eq-height-seed-coefficient}
 B_{r+1}(G_{p,h})=
 \begin{cases}
 0,&N\nmid r,\\[1mm]
 \displaystyle\frac{(aN)!}{\prod_{j=1}^{s}(a\nu_j)!},
       &r=aN,
 \end{cases}
\end{equation}
where the second case includes $a=0$. Consequently
\begin{equation}\label{eq-height-seed-vanishing}
 B_t(G_{p,h})=0\ (2\le t<p^h),\qquad
 v_p\bigl(B_{p^h}(G_{p,h})\bigr)=h-1.
\end{equation}
\end{proposition}
\begin{proof}
The number of entries and their sum are
\begin{align*}
 (2p-1)+(h-2)(2p-2)+(p-2)&=(2h-1)(p-1)=s,\\
 (2p-1)+2(p-1)\sum_{k=1}^{h-2}p^k+(p-2)p^{h-1}
 &=p^h-1=N.
\end{align*}
Thus $\sum_jw_j=N-1$. The list $w$ begins with $2p-2$ ones.
Before its first entry of weight $p^k$, the total of its lower weights
is $2(p^k-1)$. It therefore satisfies the hypothesis of
Lemma~\ref{lem-height-binary-sums}. The greedy vectors have the
required weighted sums, as do the prescribed prefix vectors. In
particular $u_0=0$ and $u_{N-1}=(1,\ldots,1)$.

Every displayed exponent is zero, one or two. Telescoping gives
\[
 \deg M_{j+1}
 =N-1+u_{N-1,j}-u_{0,j}=N.
\]
Only $M_1$ involves $x_1$. If exponent columns $j<k$ among the
other monomials agreed, their successive differences and $u_0=0$
would give $u_{t,j}=u_{t,k}$ for all $t$. The prefix vector at
$t=S_j$ contradicts this. All the monomials are therefore distinct.

Consider a contribution to $(x_1\cdots x_N)^r$ in $G_{p,h}^r$.
Let $n_j$ be the number of copies of $M_j$ selected. The exponent of
$x_1$ is $Nn_1$, so a contribution is possible only if $r=aN$.
Then $n_1=a$ and, putting $n'=(n_2,\ldots,n_s)$, we have
\[
 \sum_{j=2}^sn_j=a(N-1).
\]
The exponent condition at $x_{t+1}$ is consequently
\[
 (u_t-u_{t-1})\cdot n'=a.
\]
Summing from $u_0=0$ gives $u_t\cdot n'=at$.
At $t=S_j$, the prefix vectors give
$n_2+\cdots+n_{j+1}=aS_j$. Successive differences force
$n_{j+1}=aw_j$. Conversely the vector $n=a\nu$ has the required
sum and every required exponent, since $w\cdot u_t=t$.
There is exactly one count vector, and the multinomial theorem gives
\eqref{eq-height-seed-coefficient}.

For $2\le t<p^h$ one has $0<t-1<N$, proving the vanishing.
At $t=p^h$ the coefficient is $N!/\prod_j\nu_j!$.
For a nonnegative integer $b$, let $s_p(b)$ be its base-$p$ digit
sum. Counting the factors divisible by each power of $p$ gives
$v_p(b!)=(b-s_p(b))/(p-1)$. Each $\nu_j$ is a power of $p$, whereas
$s_p(N)=h(p-1)$. It follows that
\[
 v_p\left(\frac{N!}{\prod_j\nu_j!}\right)
 =\frac{s-h(p-1)}{p-1}=h-1.
\]
This proves \eqref{eq-height-seed-vanishing}.
\end{proof}

The algorithm uses $N$ binary vectors of length $s-1$.
Each is obtained by at most $s-1$ comparisons and subtractions on
integers of $O(\log N)$ bits. Adjacent differences give the full
exponent table. Precomputing the squares of the variables builds
each of $M_2,\ldots,M_s$ with $O(N)$ multiplications, while repeated
squaring builds $x_1^N$ with $O(\log N)$ multiplications. This gives
an explicit division-free arithmetic circuit with
$O(Ns+\log N)$ gates. These are construction bounds in the displayed
size $N$. Since all $\nu_j\ge1$ and their sum is $N$, one has $s\le N$.
Thus the equation in Theorem~A is constructed in time polynomial in
its displayed degree, including the bit cost of the integer operations.
This is not a polynomial bound in the binary length of $h$.

\section{The hypersurfaces and their heights}
\label{sec-height-main-proof}
We now combine the integer coefficient and the smooth equation.

\begin{proof}[Proof of Theorem~\ref{thm-height-prime-field}]
First let $h\ge2$, put $q=p^h$, and take $G_{p,h}$ from
Proposition~\ref{prop-height-seed}. It has degree and variable count
$u=q-1$. Set $Q=q+p$. Then $p\mid Q$, $Q\ge u+2$, and $Q\ge q$.
Proposition~\ref{prop-height-stabilization} gives a smooth
geometrically integral hypersurface with degree and variable count
$Q+1=q+p+1$, and the required dimension $q+p-1$.

Use its displayed integer equation as a $\Z_p$-lift. The exact
coefficient identity gives
\[
 B_t(F_{G_{p,h}})=0\quad(2\le t<q),\qquad
 v_p\bigl(B_q(F_{G_{p,h}})\bigr)=h-1.
\]
By Proposition~\ref{prop-height-stienstra} its formal-group logarithm
is $T+(B_q/q)T^q+O(T^{q+1})$.
Lemma~\ref{lem-height-truncated-log} proves that its height is $h$.

For $h=1$, take the integer Fermat polynomial
\[
 G=x_1^{p-1}+\cdots+x_{p-1}^{p-1}
\]
of degree $u=p-1$ in $p-1$ variables. For $2\le t<p$, a diagonal
contribution is impossible: all exponents of each variable are
multiples of $p-1$, whereas the target exponent lies strictly
between zero and $p-1$. At $t=p$, every one of the $p-1$ monomials
must occur once, giving $B_p(G)=(p-1)!$, a $p$-adic unit.
This also covers $p=2$, when $G=x_1$ and there are no intermediate
values of $t$. Set $Q=2p$. Then $Q\ge u+2$ and $Q\ge p$.
The same two propositions and the same logarithmic lemma give a
smooth hypersurface of height one with degree and variable count
$2p+1=p^1+p+1$.

Every step of the binary construction and every term of
\eqref{eq-height-smooth-equation} is specified. Reducing these
integer coefficients modulo $p$ gives the promised equation over
the prime field.
\end{proof}

\begin{corollary}[Larger degrees]
\label{cor-height-larger-degrees}
Fix $p$ and $h\ge1$. For every integer $d\ge p^h+p+1$ with
$d\equiv1\pmod p$, there is an explicit smooth geometrically integral
anticanonical hypersurface of degree $d$ in $\PP^{d-1}_{\F_p}$
whose top Artin--Mazur formal group has height $h$.
\end{corollary}
\begin{proof}
Use the same coefficient polynomial as in the proof of Theorem~A and
set $Q=d-1$. It is a multiple of $p$, has $Q\ge u+2$, and satisfies
$Q\ge p^h$. Proposition~\ref{prop-height-stabilization} therefore
preserves every coefficient needed for the identical logarithm
calculation. No extension of the ground field occurs.
\end{proof}

\begin{example}[Height two in characteristic two]
\label{ex-height-two}
For $p=2$ and $h=2$, the multiplicity list is $(1,1,1)$.
The vectors are $(0,0),(1,0),(1,1)$ and the coefficient polynomial is
\[
 G=x_1^3+x_2^2x_3+x_2x_3^2.
\]
It has $B_2(G)=B_3(G)=0$ and $B_4(G)=3!=6$.
With $Q=6$, the explicit smooth hypersurface in $\PP^6_{\F_2}$ is
\[
 yz\bigl((x_1^3+x_2^2x_3+x_2x_3^2)x_4x_5+x_1^5\bigr)
 +y^7+\sum_{i=1}^5x_i^7-x_1z^6=0.
\]
For its integer lift the logarithm begins
$L(T)=T+\tfrac32T^4+O(T^5)$, and hence
\[
 [2](T)=2T-21T^4+O(T^5).
\]
The first nonzero term modulo two is $T^4$, giving height two.
The larger dimension of this example is not needed to realize that
height: the earlier characteristic-two constructions already do so
in smaller dimension. It illustrates the uniform equation and the
integer precision in its proof.
\end{example}

For the next characteristic-two case, $h=3$, the multiplicity list
is $(1,1,1,2,2)$ and the first nonzero coefficient is
$B_8=7!/(2!2!)=1260$. Its valuation is two, exactly as required.
The smooth degree is eleven. These small integer calculations
illustrate Proposition~\ref{prop-height-seed}; the proposition proves
the construction for every $p$ and $h$.

\section{Scope and further questions}
The theorem settles explicit realization of every finite height over
each prime field when the dimension may grow. It gives no optimal
dimension or degree. The characteristic-two even-height examples of
Kawakami--Takamatsu--Yoshikawa show that a uniform construction can be
far from the best one for a particular prime and height.

One can therefore ask for the least dimension of a smooth
anticanonical hypersurface over $\F_p$ with a specified height, and
for constructions in smaller degrees outside the congruence class
of Corollary~\ref{cor-height-larger-degrees}. Neither question is
answered here. The degree $p^h+p+1$ is exponential in $h$ for fixed
$p$; the construction does not give an equation of polynomial size
in a binary-encoded varying height. Infinite height is also outside
the finite-height assertion.

Only finitely many coefficients are preserved by each choice of
$Q$. No equality of the entire logarithms before and after
stabilization is claimed. The intermediate coefficient polynomial
need not define a smooth variety; its formal group is never used.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, found the construction and its
proof in November 2026 and wrote the paper on 30 November 2026. Claude
Fable~5.2 (Anthropic) at effort max rewrote the first section for readers of
the field, without changing any statement. Claude Opus~5.5 (Anthropic) at
effort max followed every proof before posting, compared the cited places,
and recomputed with a program of its own the binary construction, the
diagonal coefficients of the smooth equations and the first terms of
$[p](T)$ for small $p$ and $h$; the equations and these finite checks are in
the workbench, \url{\workbenchurl}, and the records of the checks are
indexed at \url{\recordurl}. No human has checked this paper, and none of it
is formalized. The text and the programs are dedicated to the public domain
under CC0~1.0.


\begin{thebibliography}{99}
\footnotesize
\bibitem[Artin and Mazur(1977)]{height_ArtinMazur}
Michael Artin and Barry Mazur, \emph{Formal groups arising from algebraic varieties},
Annales Scientifiques de l'\'Ecole Normale Sup\'erieure (4) \textbf{10}
(1977), no.~1, 87--131. \url{https://doi.org/10.24033/asens.1322}.
\bibitem[Stienstra(1987)]{height_Stienstra}
Jan Stienstra, \emph{Formal group laws arising from algebraic varieties},
American Journal of Mathematics \textbf{109} (1987), no.~5, 907--925.
\url{https://doi.org/10.2307/2374494}.
\bibitem[Kawakami et~al.(2025a)]{height_KTYI}
Tatsuro Kawakami, Teppei Takamatsu and Shou Yoshikawa,
\emph{Fedder type criteria for quasi-F-splitting I},
arXiv:2204.10076v3, version of 21 November 2025.
\url{https://arxiv.org/abs/2204.10076v3}.
\bibitem[Kawakami et~al.(2025b)]{height_KTYII}
Tatsuro Kawakami, Teppei Takamatsu and Shou Yoshikawa,
\emph{Fedder type criteria for quasi-F-splitting II},
arXiv:2511.17270v1, 21 November 2025.
\url{https://arxiv.org/abs/2511.17270v1}.
\bibitem[The Stacks Project Authors(2026)]{height_Stacks}
The Stacks Project Authors, \emph{The Stacks Project},
\url{https://stacks.math.columbia.edu}, accessed 30 November 2026.
Tags are given at the point of use.
\bibitem[Batubara, Garzella and Pan(2025)]{height_BGP2025}
Ryan Batubara, Jack J.~Garzella and Alex Pan,
\emph{K3 surfaces of any Artin--Mazur height over $\mathbb F_5$ and
$\mathbb F_7$ via quasi-$F$-split singularities and GPU acceleration},
\href{https://arxiv.org/abs/2502.12428v3}{arXiv:2502.12428v3},
11 July 2025.
\bibitem[Batubara et~al.(2026)]{height_BGHM2026}
Ryan Batubara, Jack J.~Garzella, Yongyuan Huang and Maximus Mellberg,
\emph{Newton strata realization for hypersurfaces via explicit $p$-adic cohomology},
Research in Number Theory \textbf{12} (2026), article~110, 23~pp.
\href{https://doi.org/10.1007/s40993-026-00802-6}{doi:10.1007/s40993-026-00802-6}.
\end{thebibliography}
\end{document}